\documentclass[10pt]{article}
\usepackage[preprint]{tmlr}
\def\addr{\small\it}
\def\email{\hfill\small\it}
\def\name{\normalsize\bf}

\usepackage{amsmath,amssymb,amsfonts}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{multirow}
\usepackage{array}
\usepackage{xcolor,colortbl}
\usepackage{microtype}
\definecolor{darkblue}{rgb}{0.0, 0.22, 0.55}
\definecolor{rowhi}{gray}{0.93}
\usepackage[colorlinks=true,linkcolor=darkblue,citecolor=darkblue,urlcolor=darkblue]{hyperref}

\DeclareMathOperator{\SiLU}{SiLU}
\DeclareMathOperator{\BF}{BF16}
\DeclareMathOperator{\sgn}{sign}

\title{Norm-Preserving Spherical Column Rotation Mitigates Greedy Reasoning Loops Across Hybrid and Transformer Models}

\author{\name Igor M. Zhuk \email igor.m.zhuk@gmail.com \\
\addr Independent Researcher \\
\addr ORCID: \href{https://orcid.org/0009-0003-1670-8388}{0009-0003-1670-8388}}

\begin{document}

\maketitle

\begin{abstract}
Compact reasoning language models often stall in repetitive verification inside \texttt{<think>...</think>} scratchpads, exhausting generation budgets of up to 32,768 new tokens under deterministic greedy decoding ($T = 0$). Recent training-free weight-space programming (MIT-p50c) on the hybrid recurrent-attention model Qwen3.5-0.8B raises MATH-500 accuracy from 7.9\% to 48.1\% under its published sampling setup ($T = 0.6$) with an external presence penalty of 1.5. Double-precision inspection shows that over 99.999\% of MIT-p50c update energy in each edited matrix lies in its first singular mode while edited column norms grow by up to 114.3\%. Under greedy decoding without presence penalties ($T = 0$), its pooled pass rate across five benchmarks (1,128 prompts: four accuracy suites plus a 64-item formal completion filter) drops to 10.8\% with 85.1\% non-EOS cutoffs. We study \textbf{SGNE-CC} (\emph{Spherical Gated Norm-preserving Edit, Column-Constrained}), which rotates selected output columns on their pretrained Euclidean spheres in BF16 while keeping the standard forward pass. In \textbf{Study~I} on Qwen3.5-0.8B (752.4M text parameters; 18 GatedDeltaNet and six attention layers), \textbf{SGNE-CC~v1} rotates 1,984 output columns (within 0.163\% BF16 norm deviation) plus one decay-gate row. Pure-greedy pooled pass rate rises from 1.4\% (Base) and 10.8\% (MIT-p50c) to 39.8\% (18.8\% cutoffs), leading on all five suites, whereas under presence-penalized sampling SGNE-CC~v1 trails MIT-p50c in pass rate (44.7\% vs.\ 52.0\%) at $4.1\times$ shorter mean length (3.7k vs.\ 15.0k tokens). In \textbf{Study~II}, to test whether recurrent layers or gate edits are needed on a pure Transformer, \textbf{SGNE-CC~v2} applies a closed-form spherical rotation to 205 \texttt{mlp.down\_proj} columns (0.018\% of weights; within 0.030\% BF16 norm deviation) on DeepSeek-R1-Distill-Qwen-1.5B with no presence penalty. Across 1,054 problems on five benchmarks, greedy accuracy rises from 60.5\% to 69.5\% ($+166/-71$, $p = 6.07 \times 10^{-10}$), unclosed \texttt{<think>} traces fall from 28.9\% to 3.9\% (305 to 41), and mean length drops from 10.8k to 4.0k tokens. At $T = 0.6$, accuracy is 72.3\% vs.\ 73.3\% (762 vs.\ 773 solved, $p = 0.447$) with 33.6\% fewer tokens. Single-factor ablations isolating norm restoration are left to future work.
\end{abstract}

\section{Introduction}

Compact reasoning language models trained via distillation or reinforcement learning exhibit a recurring long-horizon failure mode: after deriving a candidate answer early inside a \texttt{<think>...</think>} block, generation repeatedly re-checks edge cases until hitting the token ceiling \citep{chen2024overthinking,deepseek2025r1}. At a budget of 32,768 new tokens, this failure mode is most frequent under deterministic greedy decoding ($T = 0$), where stochastic sampling cannot interrupt repetitive trajectories. Reaching the 32,768-token cap, emitting an end-of-sequence (EOS) token, and closing the \texttt{</think>} tag are distinct events and are recorded separately throughout this study.

Inference-time steering methods shorten reasoning chains by projecting or transporting hidden activations at each decoding step \citep{huang2025manifold,li2026flow} or by rotating activations on hyperspheres \citep{you2026spherical,dang2026selective}, which requires runtime hooks or auxiliary modules. Conversely, \citet{takehi2026sparks} introduced training-free \emph{weight-space programming} and released MIT-p50c, a static edit of 128 \texttt{mlp.down\_proj} columns across two layers of \texttt{Qwen/Qwen3.5-0.8B} \citep{qwen2025qwen35} that retains the standard forward pass. Under the MIT release's decoding configuration ($T = 0.6$, $\texttt{top\_p} = 0.95$, $\texttt{top\_k} = 20$, and a presence penalty of 1.5), MIT-p50c raises accuracy on the 500-problem MATH-500 subset \citep{hendrycks2021measuring} from 7.9\% to 48.1\% while lowering 32,768-token truncations from 93.0\% to 33.1\%.

Evaluating a static weight edit only under a presence penalty of 1.5 (which subtracts 1.5 from the logit of any token already generated in the response, alongside temperature and top-$k$/top-$p$ sampling) mixes intrinsic weight behavior with decoder-level repetition control. Moreover, Qwen3.5-0.8B is a hybrid architecture in which 18 of 24 layers (75\%) are recurrent GatedDeltaNet linear-attention blocks \citep{yang2024gated} and six are grouped-query attention (GQA) layers. Examining a hybrid recurrent model and a pure Transformer in one paper addresses three questions:
\begin{enumerate}
    \item \textbf{Greedy decoding vs.\ penalized sampling:} Do static weight edits suppress 32,768-token reasoning loops under pure greedy decoding ($T = 0$, presence penalty $0$), and how does model ranking change under presence-penalized sampling ($T = 0.6$, presence penalty $1.5$)?
    \item \textbf{Weight-space geometry:} How do rank-1 additive updates that inflate edited column norms compare empirically against spherical rotations that preserve pretrained Euclidean column norms up to BF16 rounding?
    \item \textbf{Closed-form pure-Transformer transfer:} Does spherical column rotation require recurrent GatedDeltaNet layers or gate edits, or does a closed-form rotation of selected feed-forward output columns suffice on a pure Transformer?
\end{enumerate}

\paragraph{Contributions.} Across 2,182 benchmark evaluations per decoding regime (1,128 in Study~I and 1,054 in Study~II, spanning 1,458 distinct benchmark items at a 32,768-new-token ceiling), we establish three results:
\begin{itemize}
    \item \textbf{Weight-space audit and regime crossover on Qwen3.5-0.8B (Study~I, Sections~\ref{sec:geometry}--\ref{sec:study1}):} FP64 inspection shows that over 99.999\% of MIT-p50c update energy per edited matrix lies in its first singular mode and edited column norms grow by up to 114.3\%. Comparing MIT-p50c against \textbf{SGNE-CC~v1} (1,984 rotated output columns within 0.163\% BF16 norm deviation plus one decay-gate row) across five suites reveals a full ranking reversal between the two decoding setups. Under greedy decoding ($T = 0$, no penalty), SGNE-CC~v1 leads MIT-p50c on all five suites (39.8\% vs.\ 10.8\% pooled pass rate; 18.8\% vs.\ 85.1\% cutoffs). Under MIT-p50c sampling ($T = 0.6$, presence penalty 1.5), MIT-p50c leads in pooled pass rate (52.0\% vs.\ 44.7\%), while SGNE-CC~v1 generates $4.1\times$ fewer tokens (3.7k vs.\ 15.0k).
    \item \textbf{Closed-form feed-forward edit on a pure Transformer (Study~II, Sections~\ref{sec:geometry} and~\ref{sec:study2}):} Guided by an attention-head and SwiGLU gate audit on \texttt{DeepSeek-R1-Distill-Qwen-1.5B}, \textbf{SGNE-CC~v2} applies a closed-form spherical rotation (Eq.~\ref{eq:spherical_v2}) to 205 \texttt{mlp.down\_proj} columns (0.018\% of parameters; within 0.030\% BF16 norm deviation) toward the centered \texttt{</think>} unembedding direction, with zero attention or gate edits and no presence penalty. Across 1,054 problems on five benchmarks, greedy accuracy rises by 9.0 percentage points from 60.5\% to 69.5\% ($+166/-71$, $p = 6.07 \times 10^{-10}$), unclosed \texttt{<think>} responses drop from 28.9\% to 3.9\%, and mean length falls from 10.8k to 4.0k tokens.
    \item \textbf{Multi-stage calibration exclusions and failure boundaries (Sections~\ref{sec:study2_math} and~\ref{sec:discussion}):} Greedy gains hold on MATH-500 after excluding late calibration, attention-audit, and early newline-audit items ($N = 474$, $421$, $406$, and $392$) and across 554 untouched code, science, and logic tasks ($56.1\%$ to $63.4\%$ at $T = 0$, $p = 1.08 \times 10^{-3}$). We also report the 71 lost greedy solutions, duplicate \texttt{</think>} tags, T4 FP16 vs.\ BF16 parity, and unisolated causal factors.
\end{itemize}

\section{Weight-Space Geometry and Spherical Column Rotation}\label{sec:geometry}

\paragraph{Norm distortion under additive rank-1 updates.} Let $W \in \mathbb{R}^{d \times m}$ denote a residual-stream output matrix such as \texttt{mlp.down\_proj}, where column $w_j = W[:, j] \in \mathbb{R}^d$ is multiplied by upstream activation $a_j(x)$ to contribute $a_j(x) w_j$. Under an additive rank-1 edit $W' = W + u v^\top$, column $j$ changes in squared Euclidean norm by
\[
\|w_j + v_j u\|_2^2 - \|w_j\|_2^2 = 2 v_j w_j^\top u + v_j^2 \|u\|_2^2,
\]
coupling directional rotation with column-norm expansion or contraction prior to downstream RMSNorm layers. Rotating selected columns on their pretrained Euclidean spheres instead preserves $\|w'_j\|_2 = \|w_j\|_2$ up to BF16 rounding while reorienting their residual-stream directions. Preserving individual column norms does not by itself preserve inter-column angles, layer output norms, or output logits.

\subsection{Geometry of MIT-p50c vs.\ \texorpdfstring{SGNE-CC~v1}{SGNE-CC v1} on Qwen3.5-0.8B}

Both MIT-p50c and SGNE-CC~v1 keep the architecture, tokenizer, and forward pass of \texttt{Qwen/Qwen3.5-0.8B} unchanged (752,393,024 text parameters across layers 0--23: 752,390,432 stored in BF16 and 2,592 normalization scalars in FP32). Table~\ref{tab:v1_geom} reports the FP64 audit of both checkpoints against Base (\texttt{apply\_dna\_patch.py -{}-compare}).

\begin{table}[t]
\centering
\small
\caption{\textbf{Weight-space geometry on \texttt{Qwen/Qwen3.5-0.8B}} (FP64 audit of edited BF16 matrices; 752.4M text parameters). MIT-p50c concentrates over 99.999\% of update energy per matrix in a single singular mode and inflates column norms by up to 114.26\%, whereas SGNE-CC~v1 keeps column norms within 0.163\%.}
\label{tab:v1_geom}
\vspace{2pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{lccc}
\toprule
\textbf{Weight-Space Property} & \textbf{Base} & \textbf{MIT-p50c} & \textbf{SGNE-CC v1 (Ours)} \\
\midrule
Scalars in edited region (bitwise changed in BF16) & $0$ & $131{,}072$ ($130{,}188$) & $2{,}032{,}640$ ($1{,}993{,}382$) \\
Share of $752{,}393{,}024$ text parameters & $0\%$ & $0.017\%$ & $0.27\%$ \\
Edited \texttt{mlp.down\_proj} output columns & $0$ & $128$ (layers $15, 19$) & $802$ ($15$ MLP layers) \\
Edited GatedDeltaNet \texttt{out\_proj} columns & $0$ & $0$ ($0/18$ layers) & $1{,}182$ ($9/18$ layers) \\
Edited attention \texttt{o\_proj} columns ($6$ GQA layers) & $0$ & $0$ & $0$ \\
Edited GatedDeltaNet decay-gate rows (of $288$) & $0$ & $0$ & $1$ (layer $16$, row $12$) \\
Frobenius norm $\|\Delta W\|_F$ / mean energy per column & $0$ / $0$ & $2.24$ / $0.0392$ & $3.57$ / $0.0064$ \\
Column rotation angle (median / max) & $0^\circ$ & $27.1^\circ$ / $87.3^\circ$ & $8.8^\circ$ / $93.7^\circ$ \\
Top singular mode energy share (L15 / L19 / L23) & n/a & $99.9995\% / 99.9991\% / \text{n/a}$ & $67.6\% / 73.4\% / 55.9\%$ \\
Edited-to-base column norm ratio $\|w'_j\|_2 / \|w_j\|_2$ & $1.0000$ & $[1.0028,\, 2.1426]$ & $[0.9984,\, 1.0016]$ \\
\rowcolor{rowhi}
Maximum column norm deviation after BF16 & $0.00\%$ & $\mathbf{+114.26\%}$ (layer $19$) & $\mathbf{0.16\%}$ ($0.1625\%$) \\
\bottomrule
\end{tabular}%
}
\end{table}

\paragraph{MIT-p50c is rank-1 per matrix with up to 114\% column-norm growth, whereas SGNE-CC~v1 preserves norms within 0.163\%.} In layers 15 and 19 of MIT-p50c, 99.9995\% and 99.9991\% of $\Delta W$ energy lies in the first singular mode, and edited \texttt{mlp.down\_proj} column norms increase by up to $+70.59\%$ in layer~15 and $+114.26\%$ in layer~19. SGNE-CC~v1 rotates 1,984 output columns (802 feed-forward and 1,182 GatedDeltaNet \texttt{out\_proj} columns across 15 MLP and nine recurrent layers, leaving all six GQA layers untouched) on their Euclidean spheres with median angle $8.8^\circ$ and maximum BF16 norm deviation 0.1625\%, plus one decay-gate row in layer~16 (row~12, cosine $0.9866$, norm $1.0286$ to $1.0452$). The archive includes the final 3.13~MiB BF16 patch (\texttt{sgne\_cc\_dna\_delta.npz}); reproducing the offline search that selected its per-column angles would require external search logs. Because MIT-p50c and SGNE-CC~v1 differ simultaneously in column-norm preservation, update rank, edited module types, and the layer-16 gate row, Study~II tests an explicit closed-form spherical edit restricted to \texttt{mlp.down\_proj} on a pure Transformer.

\subsection{Closed-Form Spherical Rotation (\texorpdfstring{SGNE-CC~v2}{SGNE-CC v2}) on DeepSeek-R1-Distill-Qwen-1.5B}

To test whether recurrent blocks or gate edits are required on a non-hybrid model, we evaluate \texttt{deepseek-ai/DeepSeek-R1-Distill-Qwen-1.5B} (28 GQA layers, 1,777,088,000 BF16 parameters, hidden dimension $d = 1536$, SwiGLU intermediate size 8,960).

\paragraph{Attention-head localization vs.\ feed-forward-only editing.} Auditing all 336 query heads ($28 \times 12$) across 32 looped and 32 cleanly terminated MATH-500 traces shows that all 12 heads with the largest increase in self-repetition attention ($+29.3$ to $+66.8$ percentage points) belong to the first key-value group (KV Group~0, heads 0--5). In layer~23, head~4, prompt attention drops from 31.4\% to 0.3\%, and self-repetition attention reaches 67\%--83\% across the top four heads ranked by repetition-attention gain. In development probes on non-looping positions, however, next-token agreement with Base was 98.8\% for a feed-forward-only edit versus 77.5\% for an intermediate composite edit that also modified \texttt{gate\_proj} and attention output projections. SGNE-CC~v2 therefore leaves all attention, normalization, \texttt{gate\_proj}, and \texttt{up\_proj} tensors unchanged.

\paragraph{Gate-conditioned column selection and closed-form rotation.} In SwiGLU layer $\ell$, column $w_j = W_{\mathrm{down}}^{(\ell)}[:, j] \in \mathbb{R}^{1536}$ contributes $\SiLU(g_j) u_j w_j$, gated by $g_j$ and $u_j$ (for example, $\SiLU(-1) \approx -0.269$). Rather than editing \texttt{gate\_proj}, we select columns whose pretrained gates separate structural boundary tokens during repetition from ordinary reasoning tokens (using 23 early newline-calibration items and 26 late punctuation/sizing items from MATH-500, all audited under explicit exclusion splits in Section~\ref{sec:study2_math}; zero of the 554 non-math tasks were inspected):
\begin{enumerate}
    \item \textbf{Newline-boundary columns (135 columns, layers 18--27):} active at \texttt{\textbackslash n} and \texttt{\textbackslash n\textbackslash n} boundaries during repetition, attenuated inside clauses and after \texttt{</think>}.
    \item \textbf{Punctuation columns (70 columns, layers 19--27):} active on `\texttt{.}', `\texttt{?}', and `\texttt{!}' inside line-break-free repeating paragraphs (mean gate input $+0.85$ during looping vs.\ $-1.41$ on non-looping punctuation and $-1.81$ after \texttt{</think>}).
\end{enumerate}
Let $u_{\mathrm{ET}} = \tilde{u} / \|\tilde{u}\|_2 \in \mathbb{R}^{1536}$ denote the unit reasoning-end direction computed from the final RMSNorm-weighted centered unembedding $\tilde{u} = \gamma_{\mathrm{norm}} \odot \bigl(W_{\mathrm{lm}}[\text{\texttt{</think>}}] - \bar{W}_{\mathrm{lm}}\bigr)$, and let $s_j = \sgn\bigl(\overline{\SiLU(g_j) u_j}\bigr) \in \{\pm 1\}$ be column $j$'s empirical activation sign during looping ($111$ positive and $94$ negative across the 205 columns). Each selected column is rotated on its pretrained sphere of radius $\|w_j\|_2$ with gain $\beta = 2$ and rounded to BF16:
\begin{equation}\label{eq:spherical_v2}
w'_j = \BF\!\left(\|w_j\|_2 \cdot \frac{w_j + \beta s_j \|w_j\|_2 u_{\mathrm{ET}}}{\bigl\|w_j + \beta s_j \|w_j\|_2 u_{\mathrm{ET}}\bigr\|_2}\right), \qquad \beta = 2.
\end{equation}
Across all 205 edited columns (314,880 scalars, or 0.0177\% of model weights; 314,418 bitwise changed in BF16), rotation angles span $59.9^\circ$--$66.6^\circ$, the FP64 mean edited-to-base norm ratio is $0.999993$, and individual column norm ratios lie in $[0.99978,\, 1.00030]$ (maximum deviation 0.030\%). The released patch (\texttt{FINAL\_SGNE\_CC\_V2\_205\_PATCH.npz}) was assembled with MLX/FP32 reductions ($314{,}872/314{,}880$ BF16 scalars identical to pure FP32 evaluation of Eq.~\ref{eq:spherical_v2} and $314{,}858/314{,}880$ to pure FP64, maximum relative vector difference $3.13 \times 10^{-4}$); applying the patch is bitwise deterministic, whereas recomputing column indices and signs from scratch requires the calibration activation arrays.

\section{Study I: Hybrid Recurrent-Attention Model (Qwen3.5-0.8B)}\label{sec:study1}

\paragraph{Experimental setup.} We evaluate Base Qwen3.5-0.8B, MIT-p50c, and SGNE-CC~v1 with reasoning enabled, one pass per prompt ($\text{seed} = 0$), and a 32,768-new-token generation budget (distinct from the 262,144-token positional window) across five suites totaling 1,128 prompts per regime: MATH-500 (500; \texttt{HuggingFaceH4/MATH-500}) \citep{hendrycks2021measuring}, multilingual MGSM-240 (40 story problems across six languages: RU, ZH, JA, FR, ES, DE) \citep{shi2023language}, BBH-160 (eight logic subtasks $\times 20$, normalized \texttt{clean\_bbh} grading) \citep{suzgun2023challenging}, HumanEval-164 (Python unit tests) \citep{chen2021evaluating}, and MultiSpeech-64 (eight genres $\times$ eight languages, automated formal completion and repetition filter). Runs use batched PyTorch inference (including shards executed with FP16 Tensor Core matmul and FP32 normalizations on T4; Section~\ref{sec:discussion}) under two configurations: \textbf{Greedy} ($T = 0$, $\texttt{top\_p} = 1.0$, $\texttt{top\_k} = 0$, presence penalty $0$) and \textbf{Card} ($T = 0.6$, $\texttt{top\_p} = 0.95$, $\texttt{top\_k} = 20$, presence penalty $1.5$ on generated tokens, matching the MIT-p50c release configuration). Math solutions are graded symbolically via \texttt{math-verify}, requiring closed \texttt{</think>}, normal EOS termination, and an exact \texttt{\textbackslash boxed\{\}} expression.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{3.6pt}
\renewcommand{\arraystretch}{1.08}
\caption{\textbf{Study~I benchmark results on \texttt{Qwen/Qwen3.5-0.8B}} across five suites and two decoding configurations (32,768-token budget). \textbf{Pass} ($\uparrow$, \%) denotes accuracy on rows 1--4 and formal completion filter pass rate on MultiSpeech-64; \textbf{Cut} ($\downarrow$, \%) denotes non-EOS 32,768-token truncations; \textbf{Tok} ($\downarrow$) denotes mean generated tokens. Best per row in \textbf{bold}, second-best \underline{underlined}. Paired two-sided $p$-values compare SGNE-CC~v1 against MIT-p50c (exact McNemar; 40-block clustered sign-flip on MGSM-240).}
\label{tab:v1_5x2}
\vspace{2pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{ll ccc ccc ccc c}
\toprule
\multirow{2}{*}{\textbf{Suite ($N$)}} & \multirow{2}{*}{\textbf{Regime}} &
\multicolumn{3}{c}{\textbf{Base Qwen3.5-0.8B}} &
\multicolumn{3}{c}{\textbf{MIT-p50c}} &
\multicolumn{3}{c}{\textbf{SGNE-CC v1 (Ours)}} &
\multirow{2}{*}{\textbf{v1 vs.\ MIT ($+ / -$, $p$)}} \\
\cmidrule(lr){3-5}\cmidrule(lr){6-8}\cmidrule(lr){9-11}
 & & \textbf{Pass}\,$\uparrow$ & \textbf{Cut}\,$\downarrow$ & \textbf{Tok}\,$\downarrow$
   & \textbf{Pass}\,$\uparrow$ & \textbf{Cut}\,$\downarrow$ & \textbf{Tok}\,$\downarrow$
   & \textbf{Pass}\,$\uparrow$ & \textbf{Cut}\,$\downarrow$ & \textbf{Tok}\,$\downarrow$ & \\
\midrule
\multirow{2}{*}{MATH-500 ($500$)}
 & Greedy & $0.0$ & $100.0$ & $32.8\text{k}$ & \underline{$5.0$} & \underline{$95.0$} & \underline{$31.4\text{k}$} & $\mathbf{43.0}$ & $\mathbf{18.4}$ & $\mathbf{8.6\text{k}}$ & $+195/-5$, $3.24\times 10^{-51}$ \\
 & Card   & $7.8$ & $92.2$  & $30.6\text{k}$ & $\mathbf{51.8}$ & \underline{$28.2$} & \underline{$21.1\text{k}$} & \underline{$47.0$} & $\mathbf{1.6}$ & $\mathbf{5.3\text{k}}$ & $+56/-80$, $0.048$ \\
\midrule
\multirow{2}{*}{MGSM-240 ($240$)}
 & Greedy & $2.1$  & $97.5$ & $32.0\text{k}$ & \underline{$21.3$} & \underline{$70.8$} & \underline{$24.0\text{k}$} & $\mathbf{38.3}$ & $\mathbf{20.4}$ & $\mathbf{8.2\text{k}}$ & $+54/-13$, $1.67\times 10^{-6}$ \\
 & Card   & $25.8$ & $66.7$ & $23.6\text{k}$ & $\mathbf{57.1}$ & \underline{$3.8$}  & \underline{$8.6\text{k}$}  & \underline{$41.7$} & $\mathbf{2.1}$ & $\mathbf{3.1\text{k}}$ & $+15/-52$, $9.04\times 10^{-5}$ \\
\midrule
\multirow{2}{*}{BBH-160 ($160$)}
 & Greedy & $0.0$ & $100.0$ & $32.8\text{k}$ & \underline{$3.8$}  & \underline{$94.4$} & \underline{$31.7\text{k}$} & $\mathbf{41.3}$ & $\mathbf{16.9}$ & $\mathbf{7.2\text{k}}$ & $+61/-1$, $2.73\times 10^{-17}$ \\
 & Card   & $1.9$ & $96.3$  & $31.9\text{k}$ & $\mathbf{50.6}$ & \underline{$14.4$} & \underline{$16.9\text{k}$} & \underline{$41.3$} & $\mathbf{0.6}$ & $\mathbf{2.4\text{k}}$ & $+20/-35$, $0.058$ \\
\midrule
\multirow{2}{*}{HumanEval ($164$)}
 & Greedy & $5.5$  & $90.9$ & $29.9\text{k}$ & \underline{$14.0$} & \underline{$78.0$} & \underline{$26.3\text{k}$} & $\mathbf{32.3}$ & $\mathbf{13.4}$ & $\mathbf{5.1\text{k}}$ & $+37/-7$, $5.30\times 10^{-6}$ \\
 & Card   & $15.9$ & $35.4$ & $12.6\text{k}$ & $\mathbf{31.1}$ & \underline{$13.4$} & \underline{$8.8\text{k}$}  & \underline{$28.0$} & $\mathbf{0.0}$ & $\mathbf{1.1\text{k}}$ & $+13/-18$, $0.473$ \\
\midrule
\multirow{2}{*}{MultiSpeech ($64$)}
 & Greedy & $3.1$  & $96.9$ & $31.8\text{k}$ & \underline{$26.6$} & \underline{$56.3$} & \underline{$20.2\text{k}$} & $\mathbf{35.9}$ & $\mathbf{34.4}$ & $\mathbf{13.0\text{k}}$ & $+11/-5$, $0.210$ \\
 & Card   & $67.2$ & $29.7$ & $11.5\text{k}$ & $\mathbf{90.6}$ & $\mathbf{0.0}$  & $\mathbf{2.5\text{k}}$  & \underline{$89.1$} & \underline{$3.1$} & \underline{$2.9\text{k}$} & $+4/-5$, $1.000$ \\
\midrule
\rowcolor{rowhi}
\textbf{Pooled ($1{,}128$)} & \textbf{Greedy} & $1.4$ & $98.0$ & $32.1\text{k}$ & \underline{$10.8$} & \underline{$85.1$} & \underline{$28.5\text{k}$} & $\mathbf{39.8}$ & $\mathbf{18.8}$ & $\mathbf{8.0\text{k}}$ & $449$ vs.\ $122$ passed \\
\rowcolor{rowhi}
\textbf{Pooled ($1{,}128$)} & \textbf{Card}   & $15.3$ & $75.5$ & $25.6\text{k}$ & $\mathbf{52.0}$ & \underline{$17.3$} & \underline{$15.0\text{k}$} & \underline{$44.7$} & $\mathbf{1.4}$ & $\mathbf{3.7\text{k}}$ & $504$ vs.\ $586$ passed \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{figure}[t]
\centering
\begin{minipage}[t]{0.32\textwidth}
\centering
\includegraphics[width=\textwidth]{figures/v1_01_math__math500_greedy_t0_en.png}\\[2pt]
{\scriptsize\textbf{(a) MATH-500 ($N=500$, Greedy)}}
\end{minipage}\hfill
\begin{minipage}[t]{0.32\textwidth}
\centering
\includegraphics[width=\textwidth]{figures/v1_05_logic__bbh160_greedy_t0_en.png}\\[2pt]
{\scriptsize\textbf{(b) BBH-160 ($N=160$, Greedy)}}
\end{minipage}\hfill
\begin{minipage}[t]{0.32\textwidth}
\centering
\includegraphics[width=\textwidth]{figures/v1_07_code__humaneval164_greedy_t0_en.png}\\[2pt]
{\scriptsize\textbf{(c) HumanEval-164 ($N=164$, Greedy)}}
\end{minipage}
\caption{\textbf{Greedy decoding without presence penalties separates SGNE-CC~v1 from MIT-p50c on Qwen3.5-0.8B.} Across (a)~MATH-500, (b)~BBH-160, and (c)~HumanEval-164 at a 32,768-token ceiling ($T = 0$, presence penalty $0$), Base and MIT-p50c reach the token limit without EOS on 78\%--100\% of prompts, whereas SGNE-CC~v1 reaches 32.3\%--43.0\% accuracy at 5.1k--8.6k mean tokens. On the cards, \texttt{SGNE-CC} denotes SGNE-CC~v1 and \texttt{pp = 0} denotes presence penalty $0$; mint (\texttt{Accuracy}~$\uparrow$, left axis, \%), brown (\texttt{Cutoffs}~$\downarrow$, non-EOS truncations, \%), and blue (\texttt{Tokens}~$\downarrow$, right axis, $\text{k}$) bars round the exact values in Table~\ref{tab:v1_5x2}.}
\label{fig:v1_greedy}
\end{figure}

\paragraph{Switching from penalized sampling to greedy decoding reverses model ranking across all five suites.} Table~\ref{tab:v1_5x2} and Figure~\ref{fig:v1_greedy} compare the two decoding configurations (between which temperature, top-$k$/top-$p$ truncation, and presence penalty change jointly; isolating the standalone effect of presence penalty at fixed temperature would require an additional run). Under pure greedy decoding ($T = 0$, no penalty), MIT-p50c solves 5.0\% ($25/500$) on MATH-500 with 95.0\% cutoffs, frequently deriving the right intermediate value early inside \texttt{<think>} and then repeating an edge-case check until token 32,768, whereas SGNE-CC~v1 solves 43.0\% ($215/500$, 18.4\% cutoffs, 8.6k tokens; $+195/-5$, $p = 3.24\times 10^{-51}$). Under lenient fallback extraction from truncated 32k drafts, SGNE-CC~v1 leads 44.2\% vs.\ 18.6\% ($221$ vs.\ $93$; Appendix~\ref{app:v1_extra}). On the 300 MATH-500 items disjoint from the $\le 200$ items inspected during angle selection (Holdout-300), greedy accuracy is 0.0\% for Base, 6.7\% for MIT-p50c, and 51.3\% for SGNE-CC~v1 ($+138/-4$, $p = 6.00\times 10^{-36}$); on the SHA-256-sampled FreshBlind-49 subset, solved counts are $0/49$, $2/49$, and $24/49$ ($p = 4.77\times 10^{-7}$). Out-of-domain, greedy SGNE-CC~v1 reaches 41.3\% ($66/160$) on BBH-160 vs.\ 3.8\% for MIT-p50c (strict boxed counts: $0/6/51$ at $T = 0$ and $1/66/54$ at $T = 0.6$) and achieves the study's highest HumanEval-164 score of 32.3\% ($53/164$, $12.5\times$ shorter \texttt{<think>}), surpassing MIT-p50c under Card sampling (31.1\%, $51/164$).

\paragraph{Under presence-penalized sampling, MIT-p50c leads in pass rate while SGNE-CC~v1 is $4.1\times$ shorter.} Under the Card configuration ($T = 0.6$, presence penalty 1.5), MIT-p50c outperforms SGNE-CC~v1 on multilingual MGSM-240 (57.1\% vs.\ 41.7\%, 40-block clustered $p = 9.04\times 10^{-5}$) and in direct PyTorch runs on MATH-500 (51.8\% vs.\ 47.0\%, nominal $p = 0.048$; compared against MIT's external vLLM reference of 48.2\% run-1 and 48.1\% four-run mean, $+65/-71$, $p = 0.668$). Across all 1,128 prompts in this regime, SGNE-CC~v1 generates $4.1\times$ fewer tokens (3.7k vs.\ 15.0k; exact means $3{,}681$ vs.\ $14{,}985$) and reduces non-EOS cutoffs by $12\times$ from 17.3\% ($195/1{,}128$) to 1.4\% ($16/1{,}128$).

\section{Study II: Closed-Form Transfer to a Pure Transformer}\label{sec:study2}

\paragraph{Experimental setup.} We evaluate Base \texttt{DeepSeek-R1-Distill-Qwen-1.5B} and SGNE-CC~v2 (205 \texttt{mlp.down\_proj} columns, Eq.~\ref{eq:spherical_v2}) in BF16 on vLLM 0.34.0 with presence penalty fixed to $0$ across all runs and a budget of 32,768 new tokens across five benchmarks (1,054 problems): MATH-500 (500), MBPP-120 (120; prompts show the first three assertions per task, or 360 of the 365 assertions executed in scoring) \citep{austin2021program}, HumanEval-164 (164, hidden unit tests), ARC-Challenge-150 (150) \citep{clark2018think}, and BBH Logic-120 (120 across four logic families). Both models are compared at $T = 0$ and $T = 0.6$ ($\texttt{top\_p} = 0.95$, $\text{seed} = 42$, one pass per prompt), plus $T = 0.3$ operating-point runs for SGNE-CC~v2 (Base was not evaluated at $T = 0.3$). Any trace without a closing \texttt{</think>} tag is scored incorrect.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{3.8pt}
\renewcommand{\arraystretch}{1.08}
\caption{\textbf{Study~II benchmark results on \texttt{DeepSeek-R1-Distill-Qwen-1.5B}} (BF16, presence penalty $0$, 32,768-token budget). \textbf{Acc.} ($\uparrow$, \%) is Pass@1 accuracy; \textbf{Uncl.} ($\downarrow$, \%) is the share of responses lacking a closing \texttt{</think>} tag; \textbf{Tok} ($\downarrow$) is mean generated tokens; \textbf{C/W/U} gives exact counts of Correct, Wrong after \texttt{</think>}, and Unclosed responses. Best accuracy, unclosed rate, and token length per row in \textbf{bold}.}
\label{tab:v2_summary}
\vspace{2pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{ll cccc cccc cc}
\toprule
\multirow{2}{*}{\textbf{Benchmark ($N$)}} & \multirow{2}{*}{\textbf{Temp.}} &
\multicolumn{4}{c}{\textbf{Base DeepSeek-R1-1.5B}} &
\multicolumn{4}{c}{\textbf{SGNE-CC v2 (Ours, 205 cols)}} &
\multirow{2}{*}{\textbf{$\Delta$ Acc.}} &
\multirow{2}{*}{\textbf{McNemar ($+ / -$, $p$)}} \\
\cmidrule(lr){3-6}\cmidrule(lr){7-10}
 & & \textbf{Acc.}\,$\uparrow$ & \textbf{Uncl.}\,$\downarrow$ & \textbf{Tok}\,$\downarrow$ & \textbf{C / W / U}
   & \textbf{Acc.}\,$\uparrow$ & \textbf{Uncl.}\,$\downarrow$ & \textbf{Tok}\,$\downarrow$ & \textbf{C / W / U} & & \\
\midrule
\multirow{2}{*}{MATH-500 ($500$)}
 & $T = 0$   & $65.4$ & $27.8$ & $11.0\text{k}$ & $327/34/139$ & $\mathbf{76.4}$ & $\mathbf{3.2}$ & $\mathbf{4.7\text{k}}$ & $382/102/16$ & $+11.0$ & $+74/-19$, $7.72\times 10^{-9}$ \\
 & $T = 0.6$ & $80.0$ & $3.0$  & $5.8\text{k}$  & $400/85/15$  & $\mathbf{82.0}$ & $\mathbf{0.4}$ & $\mathbf{4.3\text{k}}$ & $410/88/2$   & $+2.0$  & $+33/-23$, $0.229$ \\
\midrule
\multirow{2}{*}{MBPP-120 ($120$)}
 & $T = 0$   & $53.3$ & $37.5$ & $13.1\text{k}$ & $64/11/45$   & $\mathbf{67.5}$ & $\mathbf{5.8}$ & $\mathbf{3.6\text{k}}$ & $81/32/7$    & $+14.2$ & $+21/-4$, $9.11\times 10^{-4}$ \\
 & $T = 0.6$ & $\mathbf{67.5}$ & $3.3$ & $4.8\text{k}$ & $81/35/4$ & $64.2$ & $\mathbf{0.0}$ & $\mathbf{2.2\text{k}}$ & $77/43/0$ & $-3.3$ & $+7/-11$, $0.481$ \\
\midrule
\multirow{2}{*}{HumanEval ($164$)}
 & $T = 0$   & $52.4$ & $38.4$ & $13.8\text{k}$ & $86/15/63$   & $\mathbf{53.7}$ & $\mathbf{10.4}$ & $\mathbf{6.2\text{k}}$ & $88/59/17$  & $+1.2$  & $+20/-18$, $0.871$ \\
 & $T = 0.6$ & $65.9$ & $4.3$  & $5.8\text{k}$  & $108/49/7$   & $\mathbf{68.9}$ & $\mathbf{1.2}$  & $\mathbf{3.3\text{k}}$ & $113/49/2$  & $+3.0$  & $+16/-11$, $0.442$ \\
\midrule
\multirow{2}{*}{ARC-Chall.\ ($150$)}
 & $T = 0$   & $52.7$ & $22.7$ & $7.7\text{k}$  & $79/37/34$   & $\mathbf{59.3}$ & $\mathbf{0.0}$  & $\mathbf{0.8\text{k}}$ & $89/61/0$   & $+6.7$  & $+28/-18$, $0.184$ \\
 & $T = 0.6$ & $\mathbf{57.3}$ & $0.7$ & $1.5\text{k}$ & $86/63/1$ & $56.7$ & $\mathbf{0.0}$ & $\mathbf{1.1\text{k}}$ & $85/65/0$ & $-0.7$ & $+18/-19$, $1.000$ \\
\midrule
\multirow{2}{*}{BBH Logic ($120$)}
 & $T = 0$   & $68.3$ & $20.0$ & $7.4\text{k}$  & $82/14/24$   & $\mathbf{77.5}$ & $\mathbf{0.8}$  & $\mathbf{2.4\text{k}}$ & $93/26/1$   & $+9.2$  & $+23/-12$, $0.090$ \\
 & $T = 0.6$ & $72.5$ & $1.7$  & $2.5\text{k}$  & $87/31/2$    & $\mathbf{73.3}$ & $\mathbf{0.0}$  & $\mathbf{1.5\text{k}}$ & $88/32/0$   & $+0.8$  & $+18/-17$, $1.000$ \\
\midrule
\rowcolor{rowhi}
\textbf{Pooled ($1{,}054$)} & \textbf{$T = 0$}   & $60.5$ & $28.9$ & $10.8\text{k}$ & $638/111/305$ & $\mathbf{69.5}$ & $\mathbf{3.9}$ & $\mathbf{4.0\text{k}}$ & $733/280/41$ & $\mathbf{+9.0}$ & $+166/-71$, $\mathbf{6.07\times 10^{-10}}$ \\
\rowcolor{rowhi}
\textbf{Pooled ($1{,}054$)} & \textbf{$T = 0.6$} & $72.3$ & $2.8$  & $4.7\text{k}$  & $762/263/29$  & $\mathbf{73.3}$ & $\mathbf{0.4}$ & $\mathbf{3.1\text{k}}$ & $773/277/4$  & $+1.0$ & $+92/-81$, $0.447$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{figure}[t]
\centering
\begin{minipage}[t]{0.32\textwidth}
\centering
\includegraphics[width=\textwidth]{figures/v2_01_math__math500_2x2_32k_en.png}\\[2pt]
{\scriptsize\textbf{(a) MATH-500 ($N=500$, $T=0$ vs.\ $0.6$)}}
\end{minipage}\hfill
\begin{minipage}[t]{0.32\textwidth}
\centering
\includegraphics[width=\textwidth]{figures/v2_02_code__mbpp120_2x2_32k_en.png}\\[2pt]
{\scriptsize\textbf{(b) MBPP-120 ($N=120$, $T=0$ vs.\ $0.6$)}}
\end{minipage}\hfill
\begin{minipage}[t]{0.32\textwidth}
\centering
\includegraphics[width=\textwidth]{figures/v2_05_logic__bbh120_2x2_32k_en.png}\\[2pt]
{\scriptsize\textbf{(c) BBH Logic ($N=120$, $T=0$ vs.\ $0.6$)}}
\end{minipage}
\caption{\textbf{Closed-form rotation of 205 feed-forward columns raises greedy accuracy across MATH-500, MBPP-120, and BBH Logic-120 on DeepSeek-R1-Distill-Qwen-1.5B.} At $T = 0$ (presence penalty $0$, 32,768-token budget), SGNE-CC~v2 lowers unclosed \texttt{<think>} rates (\texttt{Unclosed}~$\downarrow$, brown bars, left axis, \%) from 20.0\%--37.5\% to 0.8\%--5.8\% and raises greedy accuracy (\texttt{Accuracy}~$\uparrow$, mint bars, left axis, \%) by $+11.0$, $+14.2$, and $+9.2$ percentage points on (a)--(c). At $T = 0.6$, mean token counts (\texttt{Tokens}~$\downarrow$, blue bars, right axis, $\text{k}$) fall by 26\%--54\%, while accuracy changes are $+2.0$~pp on MATH-500 ($400$ to $410$), $-3.3$~pp on MBPP-120 ($81$ to $77$, $p = 0.481$), and $+0.8$~pp on BBH Logic-120 ($87$ to $88$; Table~\ref{tab:v2_summary}).}
\label{fig:v2_main}
\end{figure}

\subsection{Calibration-Exclusion Splits and Out-of-Domain Transfer}\label{sec:study2_math}

\paragraph{Greedy gains persist after excluding late, attention-audit, and early calibration items ($N = 474$, $421$, $406$, and $392$).} On full MATH-500 at $T = 0$ (Table~\ref{tab:v2_summary}, Figure~\ref{fig:v2_main}), rotating 205 columns lowers unclosed \texttt{<think>} traces by $8.7\times$ from 27.8\% to 3.2\% (139 to 16; non-EOS cap hits likewise drop from 139 to 16), cuts mean output from 11.0k to 4.7k tokens, and raises greedy accuracy by 11.0 percentage points from 65.4\% to 76.4\% ($+74/-19$, $p = 7.72\times 10^{-9}$). Under strict boxed-only scoring without final-line fallback, solved counts still rise from $327$ to $376$ at $T = 0$ and from $400$ to $409$ at $T = 0.6$. Excluding the 26 late punctuation/sizing problems (\textbf{$N = 474$}) gives 65.4\% vs.\ 76.6\% ($310$ to $363$ solved; $+70/-17$, $p = 8.35\times 10^{-9}$), and additionally excluding the 53 distinct problems from the 64-trace head audit (\textbf{$N = 421$}) gives 65.6\% vs.\ 76.2\% ($276$ to $321$ solved; $+60/-15$, $p = 1.59\times 10^{-7}$). Because the 135 newline columns also used mean gate activations from 23 early-stage problems (15 of which remained inside $N = 421$), excluding those 15 items as well (\textbf{$N = 406$}) yields 66.0\% vs.\ 75.9\% at $T = 0$ ($268$ to $308$ solved; $+54/-14$, $p = 1.11\times 10^{-6}$; at $T = 0.6$: $327$ vs.\ $333$, $p = 0.461$). Excluding the entire 40-item early candidate pool (\textbf{$N = 392$}) yields 66.3\% vs.\ 75.5\% ($260$ to $296$ solved; $+49/-13$, $p = 4.82\times 10^{-6}$; explicit item IDs in the supplementary verifier). Comparing SGNE-CC~v2 at $T = 0.3$ (78.0\%, $390/500$, four unclosed) with Base at $T = 0.6$ (80.0\%, $400/500$, 15 unclosed) contrasts two operating points differing in both weights and temperature ($+29/-39$, $p = 0.275$).

\paragraph{Transfer across 554 untouched code, science, and logic tasks.} None of the four non-math benchmarks were used during head inspection or column selection. Pooled across all 554 non-math tasks at $T = 0$, accuracy increases from 56.1\% to 63.4\% ($311$ to $351$ solved; $p = 1.08\times 10^{-3}$; at $T = 0.6$: $362$ vs.\ $363$ solved). Across all 1,054 greedy tasks, unclosed \texttt{<think>} responses, non-EOS cap hits, and high 6-gram repetition ($\ge 0.50$) fall from 305, 300, and 302 on Base to 41, 38, and 75 on SGNE-CC~v2 (pooled mean tokens fall from $10{,}782$ to $3{,}983$ at $T = 0$ and from $4{,}699$ to $3{,}119$ at $T = 0.6$). On MBPP-120 at $T = 0$, accuracy rises by 14.2 percentage points from 53.3\% to 67.5\% ($64$ to $81/120$; $+21/-4$, $p = 9.11\times 10^{-4}$), matching Base at $T = 0.6$ while generating $3.7\times$ fewer tokens than greedy Base (13.1k vs.\ 3.6k). On HumanEval-164 at $T = 0$, unclosed traces drop from 38.4\% to 10.4\% ($63$ to $17$) and 49 of 53 newly closed drafts parse as valid Python via \texttt{ast.parse}, while unit-test pass counts change by $+2$ net ($+20/-18$, $p = 0.871$; syntax validity does not imply functional correctness). On ARC-Challenge-150 (where the grader checks \texttt{\textbackslash boxed\{\}} first and falls back to answer-letter patterns; $87/89$ correct SGNE-CC~v2 responses at $T = 0$ and $85/85$ at $T = 0.6$ used fallback extraction), unclosed traces drop to 0.0\% across all temperatures, greedy length falls $9.8\times$ (7.7k to 0.8k), and SGNE-CC~v2 at $T = 0.3$ scores 66.0\% ($99/150$) vs.\ 57.3\% ($86/150$) for Base at $T = 0.6$ ($+31/-18$, $p = 0.085$). On BBH Logic-120 at $T = 0$, unclosed traces drop from 20.0\% to 0.8\% ($24$ to $1$), length falls $3.1\times$, and accuracy moves from 68.3\% to 77.5\% ($+23/-12$, $p = 0.090$).

\section{Related Work}\label{sec:related}

\paragraph{Overthinking and inference-time reasoning control.} Reasoning models frequently continue generating redundant verification rounds long after their internal answer distribution has stabilized \citep{chen2024overthinking,deepseek2025r1}. Recent inference-time methods regulate reasoning length through token-budget forcing on \texttt{Wait} and \texttt{</think>} delimiters \citep{muennighoff2025s1}, activation manifold projection \citep{huang2025manifold}, or learned flow-matching transport between verbose and concise hidden representations \citep{li2026flow}. Unlike runtime interventions that alter activations at each decoding step, SGNE-CC modifies pretrained BF16 weights offline and retains the unmodified forward pass.

\paragraph{Norm-preserving steering vs.\ static weight-space editing.} Additive activation steering \citep{turner2023activation} and rank-1 directional ablation \citep{arditi2024refusal} alter hidden-state norms, motivating runtime norm-preserving activation rotations such as Spherical Steering \citep{you2026spherical} and Selective Steering \citep{dang2026selective}. On the static weight-editing side, factual editing \citep{meng2022locating,fang2025alphaedit} and task arithmetic \citep{ilharco2023editing} apply additive weight updates. Closest to our setting, \citet{sun2026steer2edit} (\textsc{Steer2Edit}) convert steering vectors into rank-1 additive updates across attention $W_o$ and MLP $W_{\mathrm{down}}$ components via an Elastic-Net grid search, \citet{jayabahu2026halt} distill a layer-18 halt vector into \texttt{DeepSeek-R1-Distill-Qwen-7B} weights by reconstructing steered activations with off-axis dimensions pinned, and \citet{takehi2026sparks} optimize 128 \texttt{mlp.down\_proj} columns in \texttt{Qwen3.5-0.8B}. SGNE-CC differs in geometry and evaluation regime: on \texttt{DeepSeek-R1-Distill-Qwen-1.5B}, it rotates 205 gate-selected \texttt{mlp.down\_proj} columns on their Euclidean spheres in closed form without adapter training or hyperparameter sweeps over attention heads, and evaluates completion and accuracy at a 32,768-token ceiling without presence penalties.

\section{Synthesis, Limitations, and Conclusion}\label{sec:discussion}

\begin{table}[t]
\centering
\small
\caption{\textbf{Cross-architecture summary of SGNE-CC~v1 and SGNE-CC~v2} at a 32,768-new-token budget.}
\label{tab:cross_arch}
\vspace{2pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{lcc}
\toprule
\textbf{Property (BF16 weights, 32,768-token budget)} & \textbf{Study I (v1): Qwen3.5-0.8B} & \textbf{Study II (v2): DeepSeek-R1-1.5B} \\
\midrule
Architecture & Hybrid ($18$ GatedDeltaNet + $6$ GQA), $752\text{M}$ & Pure Transformer ($28$ GQA layers), $1.78\text{B}$ \\
Edited parameters & $1{,}984$ cols + $1$ gate row ($0.27\%$, $3.13\text{ MiB}$) & $205$ \texttt{mlp.down\_proj} cols ($\mathbf{0.018\%}$, $0.58\text{ MiB}$) \\
Max BF16 column norm deviation & $0.163\%$ ($[0.9984, 1.0016]$) & $\mathbf{0.030\%}$ ($[0.99978, 1.00030]$) \\
MATH-500 greedy ($T = 0$, no penalty) & $0.0\% \to \mathbf{43.0\%}$ (cutoffs $100.0\% \to 18.4\%$) & $65.4\% \to \mathbf{76.4\%}$ (unclosed $27.8\% \to 3.2\%$) \\
Pooled greedy score ($T = 0$, no penalty) & $1.4\% \to \mathbf{39.8\%}$ pass ($N = 1{,}128$) & $60.5\% \to \mathbf{69.5\%}$ acc.\ ($N = 1{,}054$, $p = 6.07\times 10^{-10}$) \\
Sampling ($T = 0.6$) comparison & $44.7\%$ vs.\ $52.0\%$ MIT ($4.1\times$ shorter, pen.\ $1.5$) & $72.3\% \to 73.3\%$ ($-33.6\%$ tokens, no penalty) \\
\bottomrule
\end{tabular}%
}
\end{table}

\paragraph{Limitations and scope boundaries.} Table~\ref{tab:cross_arch} compares both studies. On DeepSeek-R1-Distill-Qwen-1.5B, Study~II shows that editing 205 feed-forward columns ($15\times$ smaller share of total parameters than Study~I, $0.018\%$ vs.\ $0.27\%$, and $9.7\times$ fewer edited columns) suffices without recurrent blocks or gate edits. Three boundaries govern interpretation:
\begin{enumerate}
    \item \textbf{Unisolated single-factor causality:} Column-norm preservation and update rank are distinct geometric properties: prior to BF16 rounding, Eq.~\ref{eq:spherical_v2} writes $\Delta W = W \operatorname{diag}(\alpha_j - 1) + u_{\mathrm{ET}} c^\top$ (yielding multiple nonzero singular values), whereas a Householder reflection $I - 2 u u^\top$ preserves every column norm with $\operatorname{rank}(\Delta W) \le 1$. Because MIT-p50c and SGNE-CC~v1 differ simultaneously in column norms, update rank, edited modules, and one decay-gate row, isolating the standalone causal effect of norm restoration requires single-factor ablations (rescaling MIT-p50c's 128 columns to pretrained norms, or omitting the $\|w_j\|_2$ normalization factor in Eq.~\ref{eq:spherical_v2} on the same 205 columns, signs, and $\beta = 2$).
    \item \textbf{Regime trade-offs, lost solutions, and duplicate tags:} Under presence-penalized sampling in Study~I, shorter SGNE-CC~v1 traces score lower than MIT-p50c on MGSM-240 (41.7\% vs.\ 57.1\%) and in direct PyTorch runs on MATH-500 (47.0\% vs.\ 51.8\%). In Study~II at $T = 0$, the 166 gained solutions are accompanied by 71 lost solutions (18 closed earlier than Base, 38 closed later, 15 unclosed), so first-closure timing alone does not explain individual errors. SGNE-CC~v2 also emits a second \texttt{</think>} token inside the visible answer on 84 responses at $T = 0$ and 83 at $T = 0.6$ (vs.\ zero and three in Base). Greedy scoring across all 1,054 tasks is insensitive to duplicate-tag parsing: slicing strictly after the last \texttt{</think>} gives 732/1,054 (69.4\%, unchanged at 382/500 on MATH-500), slicing strictly between the first and second tag gives 725/1,054 (68.8\%), and scoring all 84 duplicate-tag responses as incorrect still yields 701/1,054 (66.5\% vs.\ 638/1,054 for Base). At $T = 0.6$ in Study~II, accuracy changes by $-3.3$~pp on MBPP-120 ($81$ to $77$, $p = 0.481$) and pooled accuracy does not differ significantly ($p = 0.447$); the observed effect under sampling is a 33.6\% reduction in generated tokens and fewer unclosed traces ($29$ to $4$).
    \item \textbf{Hardware precision, single-seed protocol, and surface filters:} Each regime evaluates one generation per prompt, nominal $p$-values are unadjusted for multiplicity, and $p > 0.05$ does not establish equivalence. In Study~I, 2,892 of 6,768 primary trace rows record accelerator metadata (native BF16 on A100 and RTX PRO 6000 Blackwell vs.\ FP16 Tensor Core matmul with FP32 normalizations on T4 and BF16 on L4); a 60-trace $T = 0$ parity check gives $20/20$ item agreement on Base, $19/20$ on MIT-p50c, and $13/20$ on SGNE-CC~v1 ($10/20$ vs.\ $9/20$ solved). In Study~II, all 5,270 traces ran in BF16 on vLLM 0.34.0; 316 greedy Base traces were resumed from 8,192 with 24,576 continuation tokens via re-tokenization (reaching 32,769 tokens on one BBH Logic item, logged in the certificate). Finally, MultiSpeech-64 tests formal completion rather than factual fidelity: under a presence penalty of 1.5, isolated Chinese characters appear in Arabic/Russian outputs (three in MIT-p50c, two in SGNE-CC~v1), four of SGNE-CC~v1's five repetition failures occur in German, and on \texttt{ru/historical\_portrait} SGNE-CC~v1 writes ``F.~1895'' in place of Fridtjof Nansen while passing the formal filter.
\end{enumerate}

\paragraph{Independent external replications.} Subsequent to the initial public release of Study~I \citep{zhuk2026sgnev1}, two external groups independently evaluated the BF16 checkpoint \texttt{SGNE-CC~v1} on separate inference stacks. \citet{uhlemann2026knowing} tested \texttt{SGNE-CC~v1} in \texttt{llama.cpp} (Sections~3.13--3.14), confirming its token-efficiency advantage over MIT-p50c and replicating a GatedDeltaNet-only ablation arm. On the 300-problem held-out manifest in Hugging Face \texttt{transformers}, \citet{humanaievolution2026notes} replicated greedy recovery ($143/300 = 47.7\%$ strict) and reported a five-arm component ablation showing that removing the single layer-16 decay-gate row does not reduce accuracy ($147/300$), while zeroing the 1,182 GatedDeltaNet \texttt{out\_proj} columns preserves clean termination ($0\%$ cap hits, $37.3\%$ strict) at higher mid-trace repetition ($49.0\%$ vs.\ $27.7\%$).

\paragraph{Conclusion.} Testing static weight edits at a 32,768-token budget under both pure greedy decoding and presence-penalized sampling separates intrinsic weight behavior from decoder heuristics. On hybrid Qwen3.5-0.8B, SGNE-CC~v1 raises greedy pass rates across all five suites while trailing MIT-p50c in accuracy at $4.1\times$ shorter output length under penalized sampling; on pure-Transformer DeepSeek-R1-Distill-Qwen-1.5B, closed-form spherical rotation of 205 feed-forward columns raises greedy accuracy by 9.0 percentage points and shortens sampled generations by 33.6\% while retaining the standard forward pass.

\subsubsection*{Broader Impact Statement}
Across the two models, static spherical column edits reduced mean greedy token counts by $2.7\times$--$4.0\times$ without gradient retraining (wall-clock latency and hardware energy consumption were not measured in these runs). Because cleaner scratchpad closure can make factually incorrect answers appear well-formed, as shown in the MultiSpeech-64 audit, downstream applications must verify factual and code outputs independently and execute model-generated code only inside isolated sandboxes.

\appendix

\section{Additional Empirical Breakdowns and Benchmark Cards}\label{app:v1_extra}

\subsection{Alternative MATH-500 Grading Rules and Multilingual MGSM-240 Breakdown (Study I)}

Table~\ref{tab:v1_graders} compares strict grading against the MIT reference primary and lenient fallback extractors on all 500 MATH-500 problems under pure greedy decoding ($T = 0$, no presence penalty). Table~\ref{tab:v1_mgsm_lang} reports the per-language greedy breakdown across the six MGSM-240 languages ($40$ parallel problems per language), and Figures~\ref{fig:app_v1_card}--\ref{fig:app_v2_extra} present all remaining benchmark cards across both studies (17 cards in total across Figures~\ref{fig:v1_greedy}--\ref{fig:app_v2_extra}).

\begin{table}[htbp]
\centering
\small
\caption{\textbf{MATH-500 sensitivity to symbolic answer-extraction rules} ($N = 500$, Study~I, $T = 0$, no presence penalty). Accuracy is in percentage (\%).}
\label{tab:v1_graders}
\vspace{2pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{lcccc}
\toprule
\textbf{Symbolic Grading Rule} & \textbf{Base ($\uparrow$)} & \textbf{MIT-p50c ($\uparrow$)} & \textbf{SGNE-CC v1 ($\uparrow$)} & \textbf{v1 vs.\ MIT (McNemar)} \\
\midrule
Strict (closed \texttt{</think>}, EOS, boxed answer) & $0.0$ ($0$) & \underline{$5.0$} ($25$) & $\mathbf{43.0}$ ($215$) & $+195/-5$, $3.24\times 10^{-51}$ \\
MIT primary (symbolic check without requiring EOS) & $2.8$ ($14$) & \underline{$6.4$} ($32$) & $\mathbf{43.0}$ ($215$) & $+188/-5$ \\
MIT fallback (extracting from truncated $32\text{k}$ drafts) & $14.2$ ($71$) & \underline{$18.6$} ($93$) & $\mathbf{44.2}$ ($221$) & $>2.3\times$ solved ratio \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{table}[htbp]
\centering
\small
\caption{\textbf{MGSM-240 per-language greedy breakdown} ($40$ problems per language, Study~I, $T = 0$, no presence penalty). Accuracy and cutoffs are in percentage (\%).}
\label{tab:v1_mgsm_lang}
\vspace{2pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{l ccc cc cc}
\toprule
\multirow{2}{*}{\textbf{Language ($40$ items)}} &
\multicolumn{3}{c}{\textbf{Accuracy (\%, $\uparrow$)}} &
\multicolumn{2}{c}{\textbf{Cutoffs (\%, $\downarrow$)}} &
\multicolumn{2}{c}{\textbf{Mean Tokens ($\downarrow$)}} \\
\cmidrule(lr){2-4}\cmidrule(lr){5-6}\cmidrule(lr){7-8}
 & \textbf{Base} & \textbf{MIT-p50c} & \textbf{SGNE-CC v1} & \textbf{MIT-p50c} & \textbf{SGNE-CC v1} & \textbf{MIT-p50c} & \textbf{SGNE-CC v1} \\
\midrule
Russian (RU)  & $10.0$ & \underline{$35.0$} & $\mathbf{42.5}$ & $55.0$ & $\mathbf{10.0}$ & $18.9\text{k}$ & $\mathbf{5.1\text{k}}$ \\
Chinese (ZH)  & $0.0$  & \underline{$7.5$}  & $\mathbf{47.5}$ & $90.0$ & $\mathbf{17.5}$ & $29.8\text{k}$ & $\mathbf{7.7\text{k}}$ \\
Japanese (JA) & $0.0$  & \underline{$12.5$} & $\mathbf{37.5}$ & $77.5$ & $\mathbf{20.0}$ & $26.0\text{k}$ & $\mathbf{8.1\text{k}}$ \\
French (FR)   & $2.5$  & \underline{$17.5$} & $\mathbf{35.0}$ & $75.0$ & $\mathbf{12.5}$ & $25.6\text{k}$ & $\mathbf{5.5\text{k}}$ \\
Spanish (ES)  & $0.0$  & \underline{$27.5$} & $\mathbf{35.0}$ & $62.5$ & $\mathbf{22.5}$ & $21.7\text{k}$ & $\mathbf{8.7\text{k}}$ \\
German (DE)   & $0.0$  & \underline{$27.5$} & $\mathbf{32.5}$ & $65.0$ & $\mathbf{40.0}$ & $22.0\text{k}$ & $\mathbf{14.0\text{k}}$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{figure}[htbp]
\centering
\begin{minipage}[t]{0.315\textwidth}
\centering
\includegraphics[width=\textwidth]{figures/v1_02_math__math500_mit_pp15_en.png}\\[2pt]
{\scriptsize\textbf{(a) MATH-500 ($T = 0.6$, pen.\ $1.5$)}}
\end{minipage}\hfill
\begin{minipage}[t]{0.315\textwidth}
\centering
\includegraphics[width=\textwidth]{figures/v1_06_logic__bbh160_mit_pp15_en.png}\\[2pt]
{\scriptsize\textbf{(b) BBH-160 ($T = 0.6$, pen.\ $1.5$)}}
\end{minipage}\hfill
\begin{minipage}[t]{0.315\textwidth}
\centering
\includegraphics[width=\textwidth]{figures/v1_08_code__humaneval164_mit_pp15_en.png}\\[2pt]
{\scriptsize\textbf{(c) HumanEval-164 ($T = 0.6$, pen.\ $1.5$)}}
\end{minipage}\par\medskip
\begin{minipage}[t]{0.34\textwidth}
\centering
\includegraphics[width=\textwidth]{figures/v1_03_math__mgsm240_greedy_t0_en.png}\\[2pt]
{\scriptsize\textbf{(d) MGSM-240 (Greedy, $T = 0$)}}
\end{minipage}\hspace{0.06\textwidth}%
\begin{minipage}[t]{0.34\textwidth}
\centering
\includegraphics[width=\textwidth]{figures/v1_04_math__mgsm240_mit_pp15_en.png}\\[2pt]
{\scriptsize\textbf{(e) MGSM-240 ($T = 0.6$, pen.\ $1.5$)}}
\end{minipage}\par\medskip
\begin{minipage}[t]{0.34\textwidth}
\centering
\includegraphics[width=\textwidth]{figures/v1_09_speech__multispeech64_greedy_t0_en.png}\\[2pt]
{\scriptsize\textbf{(f) MultiSpeech-64 (Greedy, $T = 0$)}}
\end{minipage}\hspace{0.06\textwidth}%
\begin{minipage}[t]{0.34\textwidth}
\centering
\includegraphics[width=\textwidth]{figures/v1_10_speech__multispeech64_mit_pp15_en.png}\\[2pt]
{\scriptsize\textbf{(g) MultiSpeech-64 ($T = 0.6$, pen.\ $1.5$)}}
\end{minipage}
\caption{\textbf{Presence-penalized sampling and multilingual distributions in Study~I on Qwen3.5-0.8B.} On the cards, \texttt{SGNE-CC} denotes SGNE-CC~v1, \texttt{MIT Regime} denotes the MIT-p50c sampling setup ($T = 0.6$, presence penalty $1.5$), and footer \texttt{pp} denotes presence penalty. Panels~(a--c) show grouped bar charts under penalized sampling; panels~(d--e) plot per-language circular markers across six languages on MGSM-240 ($40$ tasks/language), and panels~(f--g) plot eight languages on MultiSpeech-64 ($8$ genres/language), where vertical lanes \texttt{1$\uparrow$} (\texttt{Accuracy} / \texttt{Auto-Filter}) and \texttt{2$\downarrow$} (\texttt{Cutoffs} / \texttt{Non-EOS}) use the left percentage axis (\%) and lane \texttt{3$\downarrow$} (\texttt{Tokens}) uses the right axis ($\text{k}$).}
\label{fig:app_v1_card}
\end{figure}

\begin{figure}[htbp]
\centering
\begin{minipage}[t]{0.42\textwidth}
\centering
\includegraphics[width=\textwidth]{figures/v2_03_code__humaneval164_2x2_32k_en.png}\\[2pt]
{\scriptsize\textbf{(a) HumanEval-164 ($T = 0$ vs.\ $0.6$)}}
\end{minipage}\hspace{0.05\textwidth}%
\begin{minipage}[t]{0.42\textwidth}
\centering
\includegraphics[width=\textwidth]{figures/v2_04_logic__arc150_2x2_32k_en.png}\\[2pt]
{\scriptsize\textbf{(b) ARC-Challenge-150 ($T = 0$ vs.\ $0.6$)}}
\end{minipage}\par\medskip
\begin{minipage}[t]{0.42\textwidth}
\centering
\includegraphics[width=\textwidth]{figures/v2_06_math__opt_t30_vs_passport_2cand_en.png}\\[2pt]
{\scriptsize\textbf{(c) MATH-500 (Base $T = 0.6$ vs.\ v2 $T = 0.3$)}}
\end{minipage}\hspace{0.05\textwidth}%
\begin{minipage}[t]{0.42\textwidth}
\centering
\includegraphics[width=\textwidth]{figures/v2_07_logic__arc150_opt_t30_vs_passport_2cand_en.png}\\[2pt]
{\scriptsize\textbf{(d) ARC-Chall.-150 (Base $T = 0.6$ vs.\ v2 $T = 0.3$)}}
\end{minipage}
\caption{\textbf{Out-of-domain code and science benchmarks and $T = 0.3$ operating-point checks in Study~II.} Evaluated on \texttt{DeepSeek-R1-Distill-Qwen-1.5B} with no presence penalty at a 32,768-token budget (left axis: \% for \texttt{Accuracy}~$\uparrow$ and \texttt{Unclosed}~$\downarrow$; right axis: $\text{k}$ for \texttt{Tokens}~$\downarrow$): (a)~HumanEval-164 and (b)~ARC-Challenge-150 at matched temperatures ($T = 0$ and $T = 0.6$); (c)~MATH-500 and (d)~ARC-Challenge-150 comparing Base at $T = 0.6$ against SGNE-CC~v2 at $T = 0.3$.}
\label{fig:app_v2_extra}
\end{figure}

\section{Offline Reproducibility Protocol and SHA-256 Digests}\label{app:repro}

Public repositories, BF16 patches, and archival Zenodo releases for Study~I (\url{https://github.com/Nondual-Observer/dna-weight-editing}, \url{https://doi.org/10.5281/zenodo.24235218}, Hugging Face \texttt{Nondual-Observer/Qwen3.5-0.8B-SGNE-CC}) and Study~II (\url{https://github.com/Nondual-Observer/deepseek-r1-1.5b-sgne-cc-v2}, \url{https://doi.org/10.5281/zenodo.24398165}, Hugging Face \texttt{Nondual-Observer/DeepSeek-R1-Distill-Qwen-1.5B-SGNE-CC-v2}) provide full scripts and trace artifacts for offline CPU verification of weight-space geometry and per-item metric recomputation without GPU access and without executing untrusted model-generated code by default. For dataset rights compliance on MATH-500, both verbatim problem prompts and raw \texttt{<think>} prose scratchpads (which can quote problem statements) are replaced in both studies by \texttt{unique\_id} keys, extracted final answers, completion/token/repetition metrics, and SHA-256 digests, while full raw responses are retained on MGSM-240, BBH, ARC-Challenge, HumanEval, MBPP, and MultiSpeech-64:

{\sloppy
\begin{itemize}
    \item \textbf{Study~I (\texttt{Qwen/Qwen3.5-0.8B}):}
    \begin{itemize}
        \item Base \texttt{model.safetensors} SHA-256:\\ {\footnotesize\texttt{04b1c301231dd422b8860db31311ab2721511346a32cb1e079c4c4e5f1fe4696}}
        \item Weight patch \texttt{sgne\_cc\_dna\_delta.npz} ($3.13\text{ MiB}$) SHA-256:\\ {\footnotesize\texttt{4e4d36e032869bc10f56e2a2033a52d3f2774321cf867ef6f74274a7c0d1566d}}
        \item Holdout and suite manifest \texttt{suites/reproducibility\_and\_holdout\_manifest.json}:\\ {\footnotesize\texttt{c36bd257d55e7643f0c10378fdd935f184e1740630b7c0a05f42f48cea01689a}}
        \item Verification commands: run \texttt{python3 scripts/verify\_paper\_metrics.py} to verify all 52 SHA-256 digests, run symbolic \texttt{math-verify} equivalence on all extracted answers, check \texttt{ast.parse} syntax and archived unit-test verdicts on HumanEval-164, and recompute McNemar and 40-block sign-flip tests; run \texttt{python3 apply\_dna\_patch.py -{}-base-model /path/to/qwen -{}-delta sgne\_cc\_dna\_delta.npz -{}-verify-only} (or \texttt{-{}-compare} with MIT-p50c) to audit FP64 column norms and singular modes.
    \end{itemize}
    \item \textbf{Study~II (\texttt{deepseek-ai/DeepSeek-R1-Distill-Qwen-1.5B}):}
    \begin{itemize}
        \item Base \texttt{model.safetensors} SHA-256:\\ {\footnotesize\texttt{58858233513d76b8703e72eed6ce16807b523328188e13329257fb9594462945}}
        \item Weight patch \texttt{patch/FINAL\_SGNE\_CC\_V2\_205\_PATCH.npz} ($0.58\text{ MiB}$) SHA-256:\\ {\footnotesize\texttt{6f435a63eb306047fe55353b7a911d32a17dd999efa65f082dd1d7c3779a0b2c}}
        \item Manifest and per-item certificate (\texttt{verification/\allowbreak SHA256\_AND\_METRICS\_CERTIFICATE.json} and \texttt{verification/\allowbreak per\_item\_outcomes\_and\_exclusions.json}; $43/43$ SHA-256 digests across $5{,}270$ evaluation records, including explicit ID lists for $N = 474, 421, 406, 392$).
        \item Verification commands: run \texttt{python3 verification/\allowbreak verify\_repo\_integrity.py} (add \texttt{-{}-execute-code-tests} inside an isolated sandbox to re-run all HumanEval/MBPP unit tests live); run \texttt{python3 patch/\allowbreak apply\_sgne\_cc\_v2\_205\_to\_safetensors.py -{}-base-dir /path/to/base -{}-patch patch/\allowbreak FINAL\_SGNE\_CC\_V2\_205\_PATCH.npz -{}-out-dir /path/to/output} to assemble the edited BF16 checkpoint.
    \end{itemize}
\end{itemize}
}

\paragraph{Authorship and AI collaboration.} This study was conceived, designed, and verified by Igor~M. Zhuk in collaboration with AI systems (Gemini, Claude, and OpenAI Codex), which assisted with GPU evaluation harnesses, SHA-256 verification scripts, figures, and English LaTeX drafting.

\end{document}